\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,microtype}
\usepackage[letterpaper,hmargin=1.07in,top=1.04in,bottom=1.01in,headheight=12pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{174862}
\usepackage[unicode,colorlinks=true,allcolors=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Two exact transitions in the rainbow Tur\'an problem with at most two uses per color},
  pdfauthor={Matthew Teschke},
  pdfsubject={Combinatorics and extremal graph theory},
  pdfkeywords={rainbow Tur\'an numbers, proper edge colorings, cliques, extremal graph theory, color multiplicity}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\newcommand{\PP}{\mathbb P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\ex}{\operatorname{ex}}

\newcommand{\lo}[1]{\lfloor #1\rfloor}
\newcommand{\up}[1]{\lceil #1\rceil}

\newcommand{\cB}{\mathcal B}
\title[Two transitions in the rainbow Tur\'an problem]{Two exact transitions in the rainbow Tur\'an problem\\with at most two uses per color}
\author{Matthew Teschke}
\date{24 December 2026}
\subjclass[2020]{Primary 05C35. Secondary 05C15, 05D40}
\keywords{Rainbow Tur\'an numbers, cliques, proper edge colorings, bounded color classes}
\begin{document}
\begin{abstract}
Consider properly edge-colored graphs in which each color appears at most twice. For all sufficiently large $k$ we determine the last order at which a graph containing a $K_k$ but no rainbow $K_k$ can match the Tur\'an number. Writing $r=k-1$, this order is $r^2$ for odd $r$ and $r^2-r/2+1$ for even $r$. We classify the underlying graphs at the tie. The competitors have $r-1$ parts, with cycles in one part and matchings in the others. If a $K_k$ is required, we determine the maximum number of edges at every order from the tie onward. The two extremal constructions for this problem exchange optimality at a second explicit order.
\end{abstract}
\maketitle

\section{Two transitions}
An edge coloring is \emph{proper} if incident edges have different colors. Call it \emph{admissible} if it is proper and each color occurs on at most two edges. A clique is \emph{rainbow} if its edges have distinct colors. Throughout, graphs are simple, $r=k-1$, and $T_j(n)$ denotes the balanced complete $j$-partite graph. Write $t_j(n)=e(T_j(n))$ and $b_j(n)=\binom n2-t_j(n)$.

Let $\ex_2^*(n,K_k)$ be the maximum number of edges in an $n$-vertex graph admitting an admissible coloring without a rainbow $K_k$. Let $g_2(n,k)$ be the same maximum with the added requirement that the graph contain a $K_k$. The two transition orders are
\[
\begin{array}{c|cc}
 & r\text{ odd} & r\text{ even}\\ \hline
 N & r^2 & r^2-r/2+1\\
 N_* & r^2+3r-6 & r^2+7r/2-8
\end{array}
\]

\begin{theorem}\label{thm:first}
For all sufficiently large $k$, the following hold.
\begin{enumerate}
\item $\ex_2^*(N-1,K_k)>t_r(N-1)$.
\item $\ex_2^*(N,K_k)=t_r(N)$. Besides $T_r(N)$, the extremal underlying graphs are precisely the cycle and matching constructions of Section~\ref{sec:construction} with the part sizes in Lemma~\ref{lem:cost}.
\item For every $n>N$, $\ex_2^*(n,K_k)=t_r(n)$, with $T_r(n)$ the unique underlying extremizer up to isomorphism.
\end{enumerate}
\end{theorem}

Thus the extremal value stabilizes one vertex before uniqueness does. If we require a $K_k$, a second transition occurs. With $f(s)=s(s-1)/2$, define
\begin{equation}\label{eq:F}
 F(n)=\min_{\substack{s_1+\cdots+s_{r-1}=n\\s_i\in\mathbb Z_{\ge0}}}
 \left\{ f(s_1)-s_1+\sum_{i=2}^{r-1}\big(f(s_i)-\lo{s_i/2}\big)\right\}.
\end{equation}
\begin{theorem}\label{thm:second}
For all sufficiently large $k$ and every $n\ge N$,
\[
 g_2(n,k)=\binom n2-\min\{F(n),\,b_r(n+2)-5\}.
\]
The costs agree at $N_*$. The first is smaller for $N\le n<N_*$ and the second for $n>N_*$.
\end{theorem}

\step{Prior work}
For fixed $k$ and sufficiently large $n$, Keevash, Mubayi, Sudakov and Verstra\"ete \cite[Proposition 1.1]{KMSV} established the Tur\'an value for proper colorings without a bound on the size of a color class. Uniqueness follows from \"Ozkahya and Person \cite[Theorem 2]{OP}, since in the absence of a rainbow $K_k$ their decomposition uses only single edges. Both conclusions apply here, as $T_r(n)$ may be colored with all edges distinct. Our question is where each conclusion starts to hold permanently as $k$ grows. A related problem counts copies of cliques in graphs with no rainbow clique \cite{GJ}.

For complete hosts, Bertram-Kretzberg, Lefmann, R\"odl and Wysocka \cite[Theorem 1]{BLRW} give a rainbow subset of size $\Omega(n^{2/3})$ under our restriction. For a direct comparison, at most $n^2/4$ pairs of edges have a common color. A uniform $2k$-set contains at most $(n^2/4)(2k/n)^4$ such pairs in expectation. When $n\ge3k^{3/2}$ this is less than $k$, so in a suitable sample one can delete a vertex from each surviving pair and retain a rainbow $K_k$. The ratio of the arbitrary-host uniqueness threshold to the complete-host forcing threshold is therefore $\Omega(\sqrt k)$.

In the unrestricted proper-coloring problem the threshold has order $k^3/\log k$ \cite{first}. With at most two uses per color, Theorem~\ref{thm:first} places the uniqueness threshold at $N+1\sim k^2$. Theorem~\ref{thm:second} shows that the cycle and matching construction remains optimal for $g_2$ through $N_*$. The gap $N_*-N$ is $3r-6$ for odd $r$ and $4r-9$ for even $r$. We give self-contained proofs of both results.

\section{The last competing graph}\label{sec:construction}
Use $r-1$ parts with all edges between different parts. In the first part insert vertex-disjoint cycles of lengths at least four covering the part. In every other part insert a maximum matching. Each part is triangle-free, so every $K_k$ uses internal edges in at least two parts.

Between two matching parts, for each pair of matching edges give one pair of opposite cross edges a common color. Between the first part and a matching part, orient each cycle cyclically. For each matching edge $uv$ in a fixed order and each arc $xy$, give $xu$ and $yv$ a common color. Use a fresh color for each specified pair and a private color for each unused edge. Each cycle vertex is a tail and a head exactly once, so no cross edge is used twice. This admissible coloring spoils every $K_k$.

The missing-edge count is the expression minimized in \eqref{eq:F}. The relaxation to small part sizes will be useful as a lower bound. For $n\ge N-1$ all minimizing sizes are at least four for large $r$, as the following calculation shows. The construction then contains a $K_k$ by taking an internal edge in two parts and a single vertex in each remaining part.

\begin{lemma}\label{lem:cost}
For large $r$, $F(N-1)<b_r(N-1)$, $F(N)=b_r(N)$ and $F(n)>b_r(n)$ for $n>N$. At $N$ the minimizing sizes are as follows, with the cycle part listed first.
\begin{itemize}
\item For odd $r$ the sizes are $(r+2,r+1,\ldots,r+1)$.
\item For even $r$ start with $(r+1,r,\ldots,r)$ and distribute $r/2$ extra vertices, assigning at most one to the first part and at most two to each other part.
\end{itemize}
For $n\ge N$ the sign of $F(n)-b_r(n+2)+5$ is the sign of $n-N_*$.
\end{lemma}

\begin{proof}
The marginal cost of enlarging a part of size $s$ is $s-1$ for the first part and $2\lo{s/2}$ for each other part. Both sequences are nondecreasing. Take the $n$ cheapest units across all sequences, respecting prefixes in ties. For odd $r$ all units through cost $r$ give exactly the sizes stated at $N$. For even $r$ the units below cost $r$ give $(r+1,r,\ldots,r)$ and the indicated extra units have cost $r$. Substitution gives $F(N)=b_r(N)$. The last unit costs $r$ and the next costs $r+1$ or $r$, respectively. The corresponding marginal costs for $b_r$ are $r-1,r$ when $r$ is odd and $r-1,r-1$ otherwise. This proves the adjacent comparisons. All minimizing sizes at $N-1$ are $r+O(1)$, and every minimum for larger orders can be obtained by extending a minimum there.

For $n\ge N$ put $j=\lo{n/r}\ge r-1$. At most $(r-1)(j+1)\le rj\le n$ marginal units cost less than $j$. Thus $F(n+1)-F(n)\ge j=b_r(n+1)-b_r(n)$.

For the second comparison put $j=\lo{(n+2)/r}$. The number of units below $j$ is $(r-1)j+1$ for even $j$ and $(r-1)(j+1)$ for odd $j$. Both are at most $n$ for $j\ge r+1$ since $n\ge rj-2$. For $j=r-1$ and $j=r$, the same bound follows by substituting the two parity cases for $N$ and using $n\ge N$. Hence $F(n)-b_r(n+2)+5$ is nondecreasing.

Let $d=r+3$ for odd $r$ and $d=r+4$ otherwise. The first $A=(r-1)d+1$ units give sizes $d+1,d,\ldots,d$, followed by $2r-3$ units of cost $d$. For $|n-N_*|\le1$ and large $r$, we have $A\le n\le A+2r-3$ and $r(d-1)\le n+2\le rd$. Hence
\begin{align*}
 F(n)&=(r-1)f(d)-1-(r-2)d/2+d(n-A),\\
 b_r(n+2)&=rf(d)-(rd-n-2)(d-1).
\end{align*}
Subtracting gives $F(n)-b_r(n+2)+5=n-N_*$ at these three orders. Monotonicity proves the assertion.
\end{proof}

\step{Two graphs on 25 vertices}
For $k=6$, $T_5(25)$ has 250 edges and no six-clique. The construction with a seven-cycle and three matching parts of size six has $234+7+3\cdot3=250$ edges. Six-cliques using two doubled parts number $3\cdot7\cdot3\cdot6^2+3\cdot3^2\cdot7\cdot6=3402$. Three doubled parts contribute $3\cdot7\cdot3^2+3^3=216$ more. All 3618 six-cliques have a repeated color. This example illustrates a tie between constructions without asserting optimality at $k=6$.

\step{Proof strategy}
Work in the graph of missing edges. Nearly complete groups there each supply one vertex to an independent set. Some can supply a second. At $n\asymp k^2$, conditioning on the absence of color repetitions can substantially bias which pairs are selected. We choose exceptional pairs explicitly and then sample the rest. Counting conflicts between pairs leaves only three possibilities for the number of groups. Sections~\ref{sec:labels}--\ref{sec:box} analyze them separately.

\section{Groups and an accounting identity}\label{sec:groups}
For the upper bounds and classification, it suffices to rule out a sequence of counterexamples with $k\to\infty$ and $n\ge N$. Let $J$ be an admissibly colored graph with no rainbow $K_k$, and let $G$ be its complement. We may assume
\[
 e(G)\le b_r(n+2)-5\le b_r(n)+2D,\qquad D=\lo{n/r}.
\]
Indeed, the required lower bound on missing edges in either theorem is at most $b_r(n+2)-5$ for large $r$. Pass to a subsequence on which $n/k^2\to c\in[1,\infty]$. Write $H=D+1/2$. Then $n=O(H^2)$ and $H^2/n\to c$.

Let $\cF$ consist of the four-sets supporting two edges of $J$ of the same color. Call a set \emph{clean} if it contains no member of $\cF$. Every clean independent set of $G$ has size at most $r$. Write $\Delta_i$ for the largest number of members of $\cF$ containing $i$ specified points. Then
\begin{equation}\label{eq:degrees}
 |\cF|\le n^2/4,\qquad \Delta_1\le n,\qquad \Delta_2\le n,\qquad \Delta_3\le3.
\end{equation}
Each repeated color uses two edges. At a fixed point, each incident edge has at most one mate. This also bounds $\Delta_2$. A triple in a forbidden four contains one of the two edges, giving at most three completions.

\step{Extraction}
We adapt the group argument of \cite[Section 4]{first}. For $v\in B$ put $c_B(v)=1+\deg_{G[B]}(v)$. Fix $a=10^{-5}$ and $\eta=10^{-6}$. A point is \emph{low} if its closed degree in $G$ is at most $(1+a)H$. Among unused low points take any nonempty group of size at most $(1+a)H$ with all internal closed degrees at least $(1-a/2)H$. Append unused low points with at least $(1-a)H$ neighbors in the group until none qualifies. Set the group aside and repeat until no group can be started.

Fewer than $3aH$ points are appended per start. Otherwise each of the first $\up{3aH}$ additions has at least $(1-4a)H$ neighbors in the start, whose vertices have at most $1.5aH$ outside neighbors apiece. This contradicts $3(1-4a)>1.5(1+a)$.

Let $C_i$ be the resulting $\ell$ groups, $s_i=|C_i|$, $U=\bigcup_i C_i$ and $R=V(G)\setminus U$. Then
\begin{equation}\label{eq:groups}
 (1-a/2)H\le s_i\le(1+5a)H,\qquad c_{C_i}(v)\ge(1-a)H\quad(v\in C_i).
\end{equation}
Each member misses at most $6aH$ group mates and has at most $2aH$ outside neighbors in $G$. A low point in $R$ has fewer than $(1-a)H$ neighbors in every group.

A \emph{hole} is a missing pair of $G$ inside a group. Write $M$ for their total number and $E$ for the number of $G$-edges between different groups. For $v\in R$ put
\[
 z_v=|N_G(v)\cap U|/H,\qquad x'_v=c_R(v)/H,\qquad p_v=2-x'_v-2z_v.
\]
Let $A=\{v\in R:p_v>0\}$ and $m=|A|$. For $v\in A$, $z_v<1$ and no group receives more than $(1-a)H$ neighbors of $v$. Indeed, if $z_v>1-a$ then $x'_v+z_v<2-z_v<1+a$, so $v$ is low.

Put $Q=\sum_i(s_i-H)^2$. Counting closed degrees gives
\begin{equation}\label{eq:account}
\begin{aligned}
 rH^2-r/4-4D&\le 2Hn-n-2e(G)\\
 &=\ell H^2-Q+2M-2E+H\sum_{v\in R}p_v.
\end{aligned}
\end{equation}
At $e(G)=b_r(n)$ the middle expression equals $rH^2-r/4$, since the balanced sizes are all at distance $1/2$ from $H$.

\section{Sampling the remainder}\label{sec:remainder}
In each group draw three independent uniform points with replacement, independently across groups. Propose the first point and also the first later point, if any, forming an eligible hole with it. Eligibility can be any fixed subset of the holes. We may skip specified groups. Write $X$ for the set of proposals.

Under this product law, a prescribed point in $C_i$ has probability at most $1/s_i+12aH/s_i^2\le1.01/H$ of appearing. A specified pair in one group has probability at most $4/s_i^2$. If $M_i^*$ holes are eligible in group $i$, the probability of a second proposal there is at least
\begin{equation}\label{eq:second}
 \frac{2M_i^*}{s_i^2}\left(2-\frac{6aH}{s_i}\right)\ge\frac{3M_i^*}{H^2}.
\end{equation}
Indeed, given the first point with $d$ eligible partners, the probability is $(d/s_i)(2-d/s_i)$, and $d\le6aH$. We will also use a conditioned law.

\begin{lemma}\label{lem:remainder}
For $v\in A$ put $z=z_v$, $u=1-z$ and $\sigma_v=\PP(X\cap N_G(v)=\varnothing)$. Suppose for each $v$ that
\begin{equation}\label{eq:avoid}
 \sigma_v\ge1-1.05z,\qquad
 \sigma_v\ge\max\{u^2+0.2a,\,0.23\max(a,u)\}\quad(z>0.8),
\end{equation}
where the first inequality holds for all $z$. One can select an independent set in $A$ avoiding the neighbors of $X$, of expected size at least $(\sum_{v\in A}p_v+\varepsilon m)/H$, with $\varepsilon=10^{-22}$. Every selected point lies among points activated independently with probability $1000/H$, independently of $X$.
\end{lemma}

\begin{proof}
Give points in $A$ independent uniform marks in $[0,1]$. Activate marks at most $1000/H$. First take activated points of minimum mark in their closed $G[A]$-neighborhoods and discard neighbors of $X$. With $x=c_A(v)/H$ the selection probability times $H$ is at least $\sigma_v(1-e^{-1000x})/x$. This exceeds $p_v-10^{-40}$, with a further gain of $\eta^2/10$ outside
\[
 A_0=\{v\in A:|x-1|\le\eta,\ z\le\eta,\ x'_v-x\le\eta\}.
\]
Indeed, for $x\ge0.1$ the exponential costs at most $10e^{-100}$ and
\[
 \sigma_v/x-p_v=\frac{(x-u)^2+\sigma_v-u^2}{x}+(x'_v-x).
\]
For $z\le0.8$ we have $\sigma_v-u^2\ge0.15z$. Otherwise use \eqref{eq:avoid}. Outside $A_0$ either $x'_v-x>\eta$, $z>\eta/2$ or $|x-u|>\eta/2$, and $x<2$. For $x<0.1$ the lower bound is at least $9\sigma_v$, which exceeds $2u$ by at least $0.07a$ by \eqref{eq:avoid}.

Every $w\in A_0$ has at least $\eta H$ neighbors in $A\setminus A_0$ or its closed neighborhood in $G[A_0]$ has at least $\eta^2H^2$ missing pairs. Otherwise this neighborhood has size between $(1-2\eta)H$ and $(1+\eta)H$. All its points are low since $x'_v+z_v\le1+3\eta$. Removing at most $2\eta H$ points incident with more than $\eta H$ missing pairs leaves internal closed degrees at least $(1-5\eta)H$, contradicting termination of extraction.

For each ordered induced path $v,w,y$ in $G[A_0]$ require $y,w,v$ to have marks in the first, second and third successive intervals of length $0.02/H$ starting at zero. Require every other mark in their three closed neighborhoods in $A$ to exceed $0.06/H$, and require $X$ to avoid neighbors of $v$. The probability exceeds $10^{-6}/H^3$ by a union bound over at most $6H$ other marks and \eqref{eq:avoid}. Add $v$ on this event. The earlier marks exclude $v$ and $w$ from the initial selection, and the mark of $v$ excludes all its other neighbors. Added endpoints cannot be adjacent. For each $v$ the second interval identifies $w$ among its neighbors and the first identifies $y$ among the neighbors of $w$, so the events for that $v$ are disjoint.

If $|A\setminus A_0|\ge\eta m/10$, the first gain averages at least $\eta^3/100$ for $m>0$. Otherwise fewer than $m/5$ points of $A_0$ have at least $\eta H$ neighbors outside $A_0$ in $A$, since the maximum degree there is at most $2H$. At least $m/2$ centers then supply $2\eta^2H^2$ ordered paths each. The average gain in units of $1/H$ is at least $\min\{\eta^3/100,10^{-6}\eta^2\}-10^{-40}>\varepsilon$. The case $m=0$ is immediate.
\end{proof}

\step{Checking \eqref{eq:avoid}}
For each sampled group let $p_i^*$ be its product-law probability of proposing a neighbor of $v$. It suffices that, successively given avoidance in earlier groups, the hit probabilities be at most $(1+O(1/H))p_i^*$. Their sum is then at most $1.05z$. If all sampled counts $|N_G(v)\cap C_i|/H$ are at most $1/2$, avoidance has probability at least $\exp(-1.05/0.475)>0.10$ by $\log(1-y)\ge-y/(1-y)$. Otherwise let $w>1/2$ be the largest sampled count. The other avoidance factors have product at least $0.475$. In that group we may start with a nonneighbor and get no second proposal, giving product-law avoidance at least
\[
 \frac{1-w-a/2}{1+5a}\left(1-\frac{12a}{1-a/2}\right).
\]
This is bounded away from zero since $1-w\ge\max(a,u)$. Hence $\sigma_v\ge0.46(1-w-a/2)$ for large $H$. For $u<0.2$ this implies both extra bounds in \eqref{eq:avoid}, splitting at $u=a$ and using monotonicity of $0.46(u-a/2)-u^2$ on $[a,0.2]$. In particular \eqref{eq:avoid} holds in the product law.

\step{A first estimate}
Use all holes and all groups. Delete one endpoint of each edge present between different groups, at expected cost at most $1.1E/H^2$. Add the set from Lemma~\ref{lem:remainder}. For any four specified points the joint inclusion probability is $O(H^{-4})$ by group independence, the within-group pair bound and independent activation. Deleting one point per present forbidden set thus costs $O(n^2/H^4)$ in expectation. The result has at most $r$ points, so
\[
 r\ge\ell+\frac{3M-1.1E}{H^2}+\frac{\sum_{v\in A}p_v+\varepsilon m}{H}-O(n^2/H^4).
\]
With $Z=H\sum_{v\in R\setminus A}(-p_v)$, equation~\eqref{eq:account} gives
\begin{equation}\label{eq:rough}
 Q+M+0.9E+\varepsilon mH+Z\le r/4+4D+O(n^2/H^2).
\end{equation}
All terms are $O(n)$, $m=O(H)$ and $\ell=r+O(1)$ by the last two bounds on $r$ and $|p_v|\le2$ on $A$. For $c=\infty$ all terms are $o(H^2)$ and $\ell=r$ eventually by integrality. In that case proceed to Section~\ref{sec:labels} with $h=0$.

\section{Keeping specified holes}\label{sec:pins}
Assume $c$ is finite, so $H\asymp\sqrt n$. Call a hole \emph{ordinary} if at each end the sum of the number of incident holes, the number of $G$-neighbors in other groups and the number of $G$-neighbors in $A$ is at most $\log^3 n$. Write $\cB$ for these holes and $Y\subset U$ for the points failing this test. Every nonordinary hole meets $Y$. Since the sum of the tested quantities over $U$ is $2M+2E+H\sum_{v\in A}z_v=O(n)$ by \eqref{eq:rough}, we have $|Y|=O(n/\log^3 n)$. We need no bound on neighbors in $R\setminus A$. Pass to a subsequence with $|\cB|/n\to x$.

The \emph{conflict graph} $L$ has vertex set $\cB$. Two holes conflict if their four endpoints are distinct and form a forbidden set. Call a fixed nonnegative integer $h$ \emph{available} if there are $\Omega(n^h)$ ordered tuples of $h$ distinct pairwise nonconflicting ordinary holes. Zero is available. By diagonal subsequence selection assume all these counts divided by $n^h$ converge. For each available $h$ we prove
\begin{equation}\label{eq:refined}
 hH^2+Q+(M-|\cB|)+0.9E+\varepsilon mH+Z\le 2|\cB|+o(n).
\end{equation}

\step{Selecting the pins}
Choose such a tuple in distinct groups with no $G$-edge among the endpoints and with the set $P$ of its $2h$ endpoints clean. Indeed, a group contains $O(H\log^3 n)=o(n)$ ordinary holes, and only $O(n\log^6 n)$ pairs of ordinary holes can meet a cross edge. A forbidden four across $j=3,4$ holes excludes $O(n^2\log^{3j} n\cdot n^{h-j})=o(n^h)$ tuples by \eqref{eq:degrees}. A forbidden four across two holes would be a conflict. We may also insist that each chosen group contain at most $n^{3/4}$ holes in total. The $O(n^{1/4})$ groups above that limit contain only $o(n)$ ordinary holes altogether.

Skip the $h$ chosen groups, insert $P$ directly, and use only nonordinary holes as eligible pairs elsewhere. Condition the independent group proposals on $X\cup P$ being clean.

\step{Local conditioning}
For every forbidden set in $U$ realizable together with $P$, the bad event requires all its points outside $P$ to be proposed. Each bad event depends on at most four group variables. For a fixed sampled group the sums of probabilities of incident bad events with zero, one, two or three pins are respectively at most constants times
\[
 \frac{Hn}{H^4},\qquad \frac{n}{H^3},\qquad
 \frac{H\Delta_3}{H^2},\qquad \frac{\Delta_3}{H}.
\]
For zero pins, sum over $O(H)$ points of the group and use $\Delta_1\le n$. With one pin the bound sums over all groups. With two pins, choose a point of the specified group and apply the triple completion bound. With three pins, apply that bound directly. The total is $O(1/H)$. This conclusion persists if we restrict proposals separately in any number of groups, provided the allowed outcomes in each such group have probability bounded below by a fixed positive constant. Each bad event involves at most four such restrictions.

Here is the local lemma estimate we use. Under these incident bounds, avoidance has positive probability. For any event on boundedly many variables, conditioning on avoiding any subfamily raises its probability by at most a factor $1+O(1/H)$. To see this, induct on the number of avoided events, first proving a factor of two for a bad event given avoidance of others. Positivity at each stage follows by adding one avoided event to a smaller family, using the preceding factor of two. Condition first on avoiding events on variables disjoint from the event under test. This leaves its probability unchanged. If any avoided events remain, the family already conditioned on is smaller, so by induction and a union bound the conditional probability of avoiding the remaining events is at least $1-O(1/H)$. Division proves the claim. The same argument now applies to any bounded test.

Restricting earlier groups to propose no neighbor of $v\in A$ gives the sufficient conditional estimates for \eqref{eq:avoid}. Each restriction has product probability bounded away from zero by the check in Section~\ref{sec:remainder}. The expected loss to cross edges is again at most $1.1E/H^2$ for large $H$.

\step{Retaining the second proposals}
Write $B_i$ for the event of proposing two points in group $i$, $D_i$ for avoidance of all bad events not using group $i$, and $\mathcal E_i$ for the family of incident bad events. Let $\mathcal C$ denote avoidance of all bad events and let $\PP$ refer to the original product law. Independence gives $\PP(B_i\mid D_i)=\PP(B_i)$. Since $\PP(\mathcal C\mid D_i)\le1$,
\[
 \PP(B_i\mid\mathcal C)\ge
 \PP(B_i)-\sum_{E'\in\mathcal E_i}\PP(B_i\cap E'\mid D_i).
\]
Each summand is at most $(1+O(1/H))\PP(B_i\cap E')$ by local conditioning.

The total subtracted over all groups is $o(1)$. With one or three pins the raw bad probabilities already sum to $O(n/H^3+1/H)$ and each is counted at most four times. For zero and two pins the bounds on the product-law intersection sums are
\[
\begin{array}{c|cc}
 \text{Pins} & \text{Both proposals in the four} & \text{One proposal in the four}\\ \hline
 0 & O(|Y|n/H^4) & O(Mn/H^5)\\
 2 & O(|Y|\Delta_3/H^2) & O(M\Delta_3/H^3).
\end{array}
\]
Indeed, when both proposals participate, the eligible hole meets $Y$. Otherwise specify the eligible pair and a forbidden set through one of its endpoints, accounting also for the additional proposed point. With two pins the specified endpoint and the pins leave at most $\Delta_3$ completions. All four bounds tend to zero. Equation~\eqref{eq:second} thus gives expected gain at least $3(M-|\cB|)/H^2-o(1)$, as the skipped groups lose at most $O_h(n^{3/4}/H^2)=o(1)$ from this lower bound.

\step{Finishing the estimate}
Use Lemma~\ref{lem:remainder} with activation independent of the conditioned proposals. Delete neighbors of $P$ in both $X$ and the selected part of $A$ at total expected cost $O_h(\log^3 n/H)$ since the pins are ordinary. Forbidden sets involving $A$ cost $o(1)$ extra deletions. With zero, one, two or three pins their expected counts are bounded respectively by constants times
\[
 mn/H^4,\qquad n/H^3,\qquad m\Delta_3/H^2,\qquad \Delta_3/H.
\]
Here we use the local upper estimate on proposals and independent activation. The $h$ doubled groups contribute $h$ extra points, giving
\[
 r\ge\ell+h+\frac{3(M-|\cB|)-1.1E}{H^2}
      +\frac{\sum_{v\in A}p_v+\varepsilon m}{H}-o(1).
\]
Combining this with \eqref{eq:account} gives \eqref{eq:refined}, since $H^2\asymp n$ and $3(M-|\cB|)-2M=(M-|\cB|)-2|\cB|$.

\section{The only possible densities}\label{sec:density}
Take $h$ largest available. This exists since \eqref{eq:refined} gives $hc\le 2x$ for
every available $h$. Recall that $L$ is the conflict graph on the ordinary
holes $\mathcal B$ and $|\mathcal B|=(x+o(1))n$.

\step{Incident edges}
Each ordinary hole has $o(n)$ possible partners in its own group, uniformly,
since a group contains $O(H\log^3 n)$ ordinary holes. For an ordinary hole $uv$,
at most one conflict across groups can be witnessed by the color of $uv$
itself. Each other such conflict uses a cross edge at $u$ paired with
a cross edge at $v$. The edge at $u$ determines its unique mate, hence
both $v$ and the partner hole. The cross edges counted at $u$ are therefore
distinct even across different holes incident with $u$. Thus for any fixed number $t$ of ordinary holes $e_1,\ldots,e_t$ incident with $u$,
\begin{equation}\label{eq:incident}
 \sum_{i=1}^t d_L(e_i)\le n+o(n).
\end{equation}
In particular,
for any fixed $\rho>0$ the holes of $L$-degree greater than
$(1/2+\rho)n$ form a matching on the original points. There are at most $n/2$ of them.

\step{Greedy count}
For every fixed integer $s\ge0$ and $\xi>0$, any
$\mathcal S\subseteq\mathcal B$ of size at least $(s/2+\xi)n$
contains $\Omega_{s,\xi}(n^{s+1})$ ordered independent
$(s+1)$-tuples in $L$. Set $\rho=\xi/(4(s+1))$.
For each of the first $s$ choices select a remaining hole of degree at most
$(1/2+\rho)n$ in $L$ and delete its closed neighborhood from the candidates.
After $j\le s$ choices at least
\[
 (s/2+\xi)n-j\big((1/2+\rho)n+1\big)
 \ \ge\ \big((s-j)/2+\xi/2\big)n
\]
candidates remain for large $n$. For $j<s$, at most $n/2$ of these
are ineligible by the matching bound. The last choice is unrestricted.
Thus each step offers at least $\xi n/2$ choices. This also proves the claim for $s=0$.

Apply the count with $s=h$ to $\mathcal B$. If $x>h/2$, then
$h+1$ is available, a contradiction. Since $hc\le2x$ and $c\ge1$,
we have $x=h/2$, with $c=1$ if $h>0$.

For $h>0$, any ordinary hole of degree below $2n/5$ has at least
$((h-1)/2+1/20)n$ nonneighbors other than itself for large $n$.
Applying the count there with $s=h-1$ gives $\Omega(n^h)$ independent
$(h+1)$-tuples starting with that hole. There are $o(n^{h+1})$
such tuples in total by maximality and the subsequence choice in Section~\ref{sec:pins}.
Thus discarding these low-degree holes loses only $o(n)$ holes.
The remaining family $\mathcal B_0$ has maximum degree at most two
on the original points, since three holes at a point would require
at least $(6/5-o(1))n$ distinct incident edges there.
Consequently $x\le1$ and $h\le2$. Thus $(h,x)$ is one of $(0,0),(1,1/2),(2,1)$.

Finally $hc=2x$ forces every nonnegative error in \eqref{eq:refined} to be $o(n)$.
The final sampling inequality in Section~\ref{sec:pins} gives $\ell+h\le r+o(1)$.
Substituting $M=|\mathcal B|+o(n)$ and
$H\sum_{v\in R}p_v=o(n)$ into \eqref{eq:account} gives $r\le\ell+h+o(1)$.
Here $2|\mathcal B|=hH^2+o(n)$ and $H^2\asymp n$ since $c$ is finite. Integrality now yields
\begin{equation}\label{eq:exact}
 Q+(M-|\mathcal B|)+E+mH+Z=o(n),\qquad \ell=r-h.
\end{equation}

\section{From the approximate partition to an exact one}\label{sec:labels}
In every case $\ell=r-h$, $s_i=D+o(D)$ uniformly, $E=o(D^2)$ and $Z=o(D^2)$. These follow from \eqref{eq:exact} for finite $c$ and directly from \eqref{eq:rough} for $c=\infty$.

\step{Extension rule}
Given a bounded clean independent set of pins, call a point \emph{available} if it is neither a pin nor adjacent in $G$ to any pin. From each of any specified groups with at least $\lambda D$ available points apiece, for fixed $\lambda>0$, one can take one point so that the enlarged set remains clean and independent. Indeed the incident estimates of Section~\ref{sec:pins} apply to independent uniform singleton choices from the available pools, since $n=O(D^2)$. Condition on cleanliness. The expected number of cross edges among the choices is then $O(E/D^2)=o(1)$, proving the rule.

\step{Assigning labels}
Put $\gamma=1/50$ and $\delta=\gamma/100$. Say that a point blocks a group if fewer than $\delta D$ points of that group are available after pinning it alone. Each group member blocks its own group by \eqref{eq:groups}. We show that each $v\in R$ also blocks some group.

Otherwise, for $h=0$ extend $v$ by all groups to reach $k$. For $h>0$ we have $H^2\sim n$, and $p_v\le2-2z_v$ gives $|N_G(v)\cap U|\le H+Z/2=o(n)$. We can pin $v$ together with $h$ holes of $\cB_0$ from distinct groups, cleanly and independently. Indeed, the $\Omega(n^h)$ count in Section~\ref{sec:pins} survives the removal of $o(n)$ holes. Since $\cB_0$ has maximum degree two on the original vertices, neighbors of $v$ eliminate only $o(n^h)$ tuples. For $h=2$ a new forbidden four through $v$ uses three points of the two holes, excluding only $O(n)$ pairs by \eqref{eq:degrees} and the degree-two bound. For $h=1$ it cannot occur. The remaining groups each have at least $\delta D-2h\log^3 n$ available points. Extension gives $1+2h+\ell-h=k$ points, a contradiction.

Label group members by their group and each remaining point by any group it blocks. A point is \emph{heavy} if it has at least $\gamma D$ neighbors in groups other than its label. All heavy points lie in $R$ by \eqref{eq:groups}. Call all other points \emph{light}. A \emph{light hole} is any pair of light points of the same label nonadjacent in $G$, now including points assigned from $R$. For $h=0$ no light hole exists, since we could pin its ends and extend by the other $\ell-1$ groups.

\step{Light degrees}
Suppose $h=1$ or $2$. If $h+1$ light holes of distinct labels were together clean and independent, extension would give $2(h+1)+\ell-h-1=k$ points. Each remaining group has at least $D-o(D)-6\gamma D$ choices. We claim that each light hole $e$ conflicts with at least $(1/2-o(1))n$ holes of $\cB_0$ of other labels. Here conflict again means that the four endpoints form a member of $\cF$.

Delete from $\cB_0$ the holes of the same label as $e$ and those meeting a $G$-neighbor of either endpoint of $e$. This costs $o(n)$ holes by the degree-two bound and $D\asymp\sqrt n$. If $h=1$, every remaining hole must conflict with $e$, and $|\cB_0|=(1/2+o(1))n$.

If $h=2$, then $|\cB_0|=(1+o(1))n$. Suppose along a subsequence that $e$ has fewer than $(1/2-\xi)n$ conflicts for some fixed $\xi>0$. Among the remaining holes at least $(1/2+\xi/2)n$ do not conflict with $e$. The greedy count of Section~\ref{sec:density} with $s=1$ gives $\Omega_\xi(n^2)$ nonconflicting pairs among them. Only $o(n^2)$ pairs repeat a label or meet a cross edge, by the degree bound on $\cB_0$, the group sizes and $E=o(n)$. Forbidden fours touching $e$ and both other holes rule out only $O(n)$ further pairs. Indeed, there are $O(n)$ fours through either end of $e$, and each choice of a relevant endpoint in each other hole leaves boundedly many choices for those holes. This gives three holes to which the extension rule applies, a contradiction.

The incident-edge count \eqref{eq:incident} works with labels in place of groups when counting these conflicts with $\cB_0$ of other labels. Three light holes at a point would require at least $(3/2-o(1))n$ distinct incident edges in $J$. Thus every light point belongs to at most two light holes.

\step{Paying for heavy points}
Let $L_i$ count light points of label $i$, let $b$ count heavy points, let $M'$ count light holes and let $P'$ count $G$-edges between light points of different labels. Each heavy point has at least $(1-\delta)D-o(D)$ neighbors in its own group and at least $\gamma D$ in the other groups, all light. Thus
\begin{equation}\label{eq:heavy}
 e(G)\ge\sum_{i=1}^{\ell}f(L_i)-(M'-P')+b(1+\gamma/2)D.
\end{equation}
Given an upper bound on $M'-P'$ nondecreasing in every $L_i$, insert the heavy points numerically one at a time into a smallest part. Each increment of the sum of $f$ costs at most $\lo{n/\ell}$ and the subtracted bound cannot decrease. We have $\lo{n/\ell}=D$ for $h=0$ and $\lo{n/\ell}=D+O(1)$ for $h>0$ since then $n\sim r^2$. This cost is strictly below the allowance per heavy point in \eqref{eq:heavy}.

For $h=0$, use $M'=0$ to obtain $e(G)\ge b_r(n)$, with equality forcing no heavy points, no cross edges and balanced cliques. For $h=2$, $M'\le\sum_i L_i$ by the degree bound, whence $e(G)\ge b_{r-2}(n)-n>F(n)$. For the strict inequality, balanced sizes in \eqref{eq:F} give
\[
 F(n)\le b_{r-1}(n)-n/2+(r-2)/2-\lo{n/(r-1)}/2\le b_{r-1}(n)-n/2.
\]
The rounding error in $b_{r-1}(n)$ relative to $n^2/(2(r-1))-n/2$ is at most $r/8$. Hence
\[
 b_{r-2}(n)-n-F(n)\ge
 \frac{n(n-(r-1)(r-2))}{2(r-1)(r-2)}-\frac r8>0
\]
for $n\ge N$ and large $r$.

\section{One exceptional part}\label{sec:exceptional}
It remains for Theorem~\ref{thm:first} to handle $h=1$. We prove
\begin{equation}\label{eq:path}
 M'-P'\le\max_j\left(L_j+\sum_{i\ne j}\lo{L_i/2}\right).
\end{equation}
In each label $i$ take a maximal packing of $g_i$ vertex-disjoint three-vertex paths in the light-hole graph. The paths need not be induced. Deleting their vertices leaves a matching. As the maximum degree is two, at most $6g_i$ edges are deleted. Thus the excess over $\lo{L_i/2}$ is at most $6g_i$.

Consider a path in each of two labels. Unless there is a $G$-edge across them, all four choices of one path edge in each must conflict. A collision using two cross edges pairs opposite corners in a $3$ by $3$ array whose rows and columns are the path vertices. At most one pair uses the center-center entry. Every other witness of this kind consumes two of the four center-end entries. Thus there are at most three such witnesses, each accounting for only one choice. At least one internal path edge in one label must therefore have the same color as an internal path edge of the other label.

Between labels $i,j$ we consequently need at least $g_i g_j-2\min(g_i,g_j)$ light cross edges of $G$, since each internal edge has at most one mate and the rectangles are edge-disjoint. Across all labels the $2\sum_i g_i$ path edges form at most $\sum_i g_i$ same-color pairs. Each such pair can account for at most one rectangle.

If $g_j=\max_i g_i\ge9$, the cross edges from $j$ to other labels pay at least $7\sum_{i\ne j}g_i$. The degree bound within $j$ gives at most $L_j$ light holes there, proving \eqref{eq:path}. Equality requires $g_i=0$ for $i\ne j$, no light cross edges of $G$, $L_j$ light holes inside $j$ and maximum matchings elsewhere.

If $\max_i g_i\le8$, put $s=\sum_i g_i$. Then
\[
 P'\ge\sum_{i<j}g_i g_j-s\ge(s^2-8s)/2-s,
\]
so
\[
 M'-P'-\sum_i\lo{L_i/2}\le 11s-s^2/2
 =121/2-(s-11)^2/2\le121/2.
\]
The right side of \eqref{eq:path} exceeds the matching sum by $\max_j\up{L_j/2}$, which tends to infinity since $L_j\ge s_j=D+o(D)$. Thus \eqref{eq:path} is strict in this case.

\begin{proof}[Conclusion of Theorem~\ref{thm:first}]
Applying \eqref{eq:heavy} and the insertion argument to \eqref{eq:path} gives $e(G)\ge F(n)$ when $h=1$. Lemma~\ref{lem:cost} leaves only equality at $N$ for a competing extremizer. All points are light. In the exceptional label the light holes form a $2$-regular graph. A triangle there would supply three clean independent pins and extend by the other $\ell-1$ groups to $k$ points. The cycles therefore have length at least four. Equality in \eqref{eq:path} gives exactly the construction of Section~\ref{sec:construction} at minimizing sizes. The other cases were settled in Section~\ref{sec:labels}, and the construction also gives the strict inequality at $N-1$.
\end{proof}

\section{The cost of keeping a clique}\label{sec:box}
Suppose now that $J$ contains a $K_k$. For Theorem~\ref{thm:second} it remains to treat $h=0$, with $r$ groups. We show that
\begin{equation}\label{eq:cost}
 e(G)\ge b_r(n+2)-5.
\end{equation}
We adapt the charging method of \cite[Section 5]{first} to force a four-set, then use the two-use limit to bound the number of possible replacements for its vertices.

\step{Counting cross edges}
For any set $S$, let $B(S)$ consist of the group indices for which fewer than $\delta D$ points are available after excluding $S$ and its neighbors. This set is monotone in $S$. If $S$ is clean and independent and $|S|\le4$, then $|B(S)|\ge|S|$. Otherwise the extension rule gives a clean independent $k$-set. A point's label belongs to its own blocked set. Consequently each missing pair in one label blocks a second group, so at least one endpoint sends at least $0.45D$ edges to groups outside its label. Call all points meeting this degree test \emph{costly}. They all belong to $R$.

Write $P_c$ for the number of edges of $G$ between labels. Let $u_i$ be the number of points of $R$ assigned label $i$, and $b_i$ the number of costly points among them. Then $\sum_i b_i\le P_c/(0.45D)$ by counting edges from costly points to original groups. The number of missing pairs within label $i$ is at most
\[
 \delta Db_i+f(u_i)-f(u_i-b_i).
\]
Indeed each missing pair touches a costly point, which misses fewer than $\delta D$ points of its own original group. The difference of the two $f$-terms counts pairs in $R$ of that label with at least one costly endpoint.

Use $f(t)=t(t-1)/2$ also for negative integers. Expanding about $D$, the excess of the complete cliques on the labels over $b_r(n)$ is $\sum_i f(s_i+u_i-D)$. Subtracting $f(u_i)-f(u_i-b_i)$ from the $i$th summand leaves $f(s_i+u_i-b_i-D)+(s_i-D)b_i$. Since $s_i=D+o(D)$ uniformly,
\[
 2D\ge e(G)-b_r(n)\ge P_c-(\delta+o(1))D\sum_i b_i.
\]
It follows that $P_c<2.01D$ and $\sum_i b_i=O(1)$. Retaining the nonnegative $f$-terms also gives $s_i+u_i=D+O(\sqrt D)$ for every label.

\step{Forcing four points}
For any $S\subseteq V(G)$ with $|S|\le4$ and any $j\in B(S)$ absent from the labels of $S$, call the edges from $S$ into $C_j$ a \emph{charge}. Each charge contains at least $(1-2\delta)D$ edges between labels. Three disjoint charges would contradict the bound on $P_c$.

Fix an independent $k$-set $I$ of $G$. Start with the singleton partition of $I$. Each current piece lists as many distinct indices as points, including all its labels and all lying in its blocked set. Initially each point lists its label. Since there are $k$ entries but only $r$ indices, two lists intersect. Merge their pieces and retain the union of their lists. Try to append enough new blocked indices to reach the new size, stopping if this is impossible. Each appended index gives a charge, since every label of the piece is already listed.

The charges in this process are disjoint. Sources lie in $I$, so charges to different groups cannot share an edge, by independence of $I$. Sources charging the same group are disjoint because larger pieces retain the earlier indices of all pieces they contain. After $t$ successful merges, the sum of $|S|-1$ over the partition is $t$. Thus during the first three attempts the merged piece has size at most $t+2\le4$. Each success needs at least one new index, so failure occurs by the third attempt.

The failed piece $W$ has $|B(W)|<|W|$, so it contains a forbidden set. Thus it is itself a forbidden four-set and has used all three merges. Every triple in $W$ is clean, whence $\cL=B(W)$ has size three. The first two charges have sources in $W$ and targets in $\cL$. All labels of $W$ are in $\cL$.

A same-label missing pair outside $W$ would give a further charge. Its overlap with the first two consists only of edges from the pair to $W$, at most eight, still impossible since $3(1-2\delta)D-8>2.01D$ for large $D$. Also, a clean independent four-set with labels in $\cL$ would charge a group outside $\cL$, while the first two charges lie entirely within those labels. Thus every independent four-set with labels in $\cL$ is forbidden.

\step{A box of repeated colors}
Relabel $\cL$ as $\{1,2,3\}$. After removing $W$ the label classes are cliques $A_i$ in $G$. For $v$ in the first three cliques write $t_v=|N_G(v)\cap W|$ and put $L_\pm=\sum_v(\pm(t_v-2))_+$, where $y_+=\max(y,0)$. Let $P_0$ count edges between the $A_i$, $P_1$ count edges from $W$ to the later cliques, and $S_0$ be the excess over $b_r(n+2)$ of the sum of $f$ on the sizes $|A_i|+2$ for $i\le3$ and $|A_i|$ otherwise. These sizes sum to $n+2$. Since $f(t+2)-f(t)=2t+1$,
\[
 e(G)=b_r(n+2)-3+S_0+P_0+P_1+L_+-L_-.
\]
Each point with $t_v\le1$ extends at least $2-t_v$ triples of $W$ to independent forbidden four-sets. Each triple already has one completion in $W$, so $\Delta_3\le3$ gives $L_-\le8$. We may assume $e(G)\le b_r(n+2)-5$, hence the nonnegative terms are bounded.

For each $i\le3$ choose a pair $Q_i\subset W$ appearing as the exact neighborhood in $W$ of more than three points of $A_i$ incident with no interclique edge. Such a pair exists since $|A_i|\to\infty$ and all but boundedly many points there have $t_v=2$ and no interclique edge. The three indexed pairs form a tree on $W$. Indeed, for a cycle, including a parallel pair, replace its vertices in $W$ by one representative of each cycle edge from its indexed clique. This gives an independent four-set with labels in $\cL$, hence a forbidden one. Varying just one representative gives more than three completions of a triple, a contradiction.

Likewise if $v\in A_i$ for $i\le3$ has its neighborhood in $W$ contained in $Q_j$ for some $j\ne i$, then $v$, a representative of $Q_j$ and $W\setminus Q_j$ contradict $\Delta_3\le3$. Thus $t_v=0$ is impossible, and a point with $t_v=1$ is attached to a tree leaf by the index of its leaf edge.

Remove one endpoint of each interclique edge between these sole-neighbor points. At least $L_--P_0$ remain. Fix a nonleaf $o$ of the tree and group each other point of $W$ with its remaining sole-neighbor points. Each nonleaf other than $o$ forms a singleton group. Distinct leaves have distinct incident tree edges, so their points lie in different cliques. Every choice of $o$ and one point per group is independent in $G$, hence a nonrainbow four-clique in $J$.

Let the three group sizes be $u\ge v\ge w$. Each is at most three by $\Delta_3\le3$. Each color collision pairs a spoke at $o$ with its one possible mate between the other two groups. Each pair of edges witnesses just one transversal. Thus
\[
 uvw\le\min(u,vw)+\min(v,uw)+\min(w,uv)\le u+v+w .
\]
For $w\ge2$ we have $uvw>u+v+w$. For $w=1$ the refined inequality rules out $(3,3,1)$ and $(3,2,1)$. Therefore $3+L_--P_0\le u+v+w\le5$. Substitution in the edge count gives \eqref{eq:cost}.

\begin{proof}[Conclusion of Theorem~\ref{thm:second}]
To attain \eqref{eq:cost}, start with $T_r(n+2)$, remove one vertex from each of three parts and add a point $o$ adjacent to exactly $x_1,x_2,x_3$ in the first, $y$ in the second, $z$ in the third and all points in every other part. Use a fresh color on each of the three pairs
\[
 (ox_1,yz),\qquad (oy,x_2z),\qquad (oz,x_3y).
\]
All other edges get private colors. Every $K_k$ uses $o$ and one point per part, so has a repeated color. If the first three original part sizes are $a_1,a_2,a_3$, the deletions remove $\sum_{i=1}^3(a_i-1)$ missing edges and the addition restores that number minus five. The two constructions now attain the two costs. The lower bounds from Sections~\ref{sec:labels}--\ref{sec:box} and the comparison in Lemma~\ref{lem:cost} complete the proof.
\end{proof}

\section*{AI assistance and review}
Matthew Teschke directed the research. AI tools were used extensively to develop constructions and proofs, check the arguments, and draft and revise the manuscript. This preprint has not been peer reviewed or formally verified.

\end{document}